\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[a4paper,left=27mm,right=27mm,top=25mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr}
\usepackage{hyperref}
\definecolor{navy}{HTML}{194D61}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,
pdftitle={Sharp Switching Counts for Small-Time Local Controllability in Dimension Three},pdfauthor={Haibo Lu}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}
\newcommand{\cA}{\mathcal A}
\newcommand{\intt}{\operatorname{int}}
\newcommand{\bang}{\mathrm{end}}
\newcommand{\pc}{\mathrm{pc}}
\newcommand{\tri}{\triangle}
\newcommand{\astar}{A_{\tri}}
\newcommand{\bstar}{B_{\tri}}
\newcommand{\rstar}{R_*}
\newcommand{\Cstar}{C_*}
\newcommand{\eps}{\varepsilon}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Sharp Switching counts for small-time local\\[3pt]
controllability in dimension three\par}
\smallskip
{\small Haibo Lu \quad$\cdot$\quad Shanghai Institute of Technology, Shanghai, China\par}
{\small Corresponding author: \href{mailto:luhaibo1985@gmail.com}{luhaibo1985@gmail.com}\par}
{\small 21 December 2026}
\end{center}
\begin{abstract}
Suppose that a finite family of real analytic vector fields is small-time
locally controllable at the origin. Agrachev asked whether a single
switch bound for that family suffices to reach a neighborhood of the
origin for every positive time budget. We give a counterexample with
two fixed affine fields in three dimensions and a direct proof of the
positive result in dimensions one and two. Thus three is the least
dimension in which the bound can fail. Both the affine pair and a
second, quadratic pair are small-time locally controllable by finite
concatenations of positive-time flows. For each pair we determine the
minimum number of switches needed to cover some neighborhood of the
origin in total time strictly less than $T$. As $T$ tends to zero,
this minimum is asymptotic to a positive constant times $T^{-2}$ for
switching between the given fields and to a positive constant times
$T^{-1/2}$ if each piece may use any constant convex combination.
We compute all four constants and determine how the scaled switch
budget governs the radius of the largest reachable ball centered at zero.
\end{abstract}
\noindent\textbf{Keywords}\quad Small-time local controllability, switched systems,
geometric control, reachable sets, switching complexity.

\section{The question and the dimension threshold}\label{sec:question}
Fix a finite family $\mathcal F$ of real analytic vector fields near
$0\in\R^n$. Let $\cA_T^{\bang}(N)$ consist of endpoints from zero of
nonempty concatenations of flows of fields in $\mathcal F$, with positive
durations of sum $\tau<T$ and at most $N$ changes of field. This means
at most $N+1$ pieces after merging equal neighbors, or exactly $N+1$
by subdivision. Write $\cA_T^{\bang}(\infty)$ for the union over finite $N$.
Small-time local controllability (STLC) means
$0\in\intt\cA_T^{\bang}(\infty)$ for every $T>0$.
For each such $T$ a finite bound $N_T$ then suffices
\cite[Sections 1.1--1.2]{Agr}. Agrachev's question (c) asks whether
one may take a single $N=N(\mathcal F)$ for all $T>0$. The neighborhood
may shrink with $T$ and the word may depend on the target.

Agrachev records a positive answer for $n\le2$, citing Petrov (1976)
\cite{Pet76} for the plane, and a four-dimensional counterexample
due to Kawski \cite{Kaw}. We prove that \emph{three is the least
dimension in which (c) fails}. Two fixed affine fields already suffice.
Appendix~\ref{sec:low} proves the low-dimensional bound directly.
Appendix~\ref{sec:four} gives a short independent three-dimensional
example with four fields.

Our \emph{affine pair} on $\R^3$ is
\begin{equation}\label{eq:aff}
\begin{aligned}
 F_-&=\left(-1+87z,\ x+(13y+97z)/2,\ -x-y/2+53z/2\right),\\
 F_+&=\left(1-87z,\ x-(5y+81z)/2,\ x+y/2-49z/2\right).
\end{aligned}
\end{equation}
The \emph{quadratic pair} is
\begin{equation}\label{eq:pair}
\begin{aligned}
 F_-&=(-1,0,-3x^2),\\
 F_+&=\left(1,\ x+(x+y/2)^2,\
        3x^2+2xy+y^2+(x+y)z-z^2/4\right).
\end{aligned}
\end{equation}
For each pair write $\dot q=(1-p)F_-+pF_+$. The original problem
($\bang$) allows only $p\in\{0,1\}$. In the extended problem ($\pc$)
each piece may use any constant $p\in[0,1]$.

For $\cA_T^{\pc}(N)$ we count each change of $p$ as one switch
and again require positive durations with sum strictly less than $T$.
Both classes use only finite words, even for $N=\infty$.
For $*\in\{\bang,\pc\}$ let
\[
 \begin{aligned}
 N_*(T)&=\min\{N\in\mathbb N_0:0\in\intt\cA_T^*(N)\},\\
 R_N^*(T)&=\sup\bigl(\{0\}\cup\{r>0:B(0,r)\subset\cA_T^*(N)\}\bigr).
 \end{aligned}
\]
Here $\mathbb N_0=\{0,1,\ldots\}$ and $\min\varnothing=\infty$. The ball is open, Euclidean
and centered at zero in the original coordinates. We call $R_N^*$ the
\emph{centered inradius} and suppress the superscript when the class is
fixed. No radius is prescribed in defining $N_*$. In particular
$N_{\pc}\le N_{\bang}$ and $R_N^{\pc}\ge R_N^{\bang}$.

\begin{theorem}\label{thm:orders}
Each pair is STLC using just its two fields. For small $T$,
\[
 N_{\bang}(T)\asymp T^{-2},\qquad N_{\pc}(T)\asymp T^{-1/2},
 \qquad R_\infty(T)\asymp T^9
\]
where the last estimate holds for both classes. In each class the indicated
order of switches suffices to cover $B(0,c_0T^9)$ for some $c_0>0$.
\end{theorem}

Thus in the original finite-family problem each pair satisfies
Agrachev's (b) and fails (c). Indeed $c_0 T^9\ge T^{10}$ for all
sufficiently small $T$. The affine example uses the least possible
polynomial degree and number of fields. Constant fields commute, so
one can group all durations by field. A single field gives at most a curve.

In Table~\ref{tab:constants}, $m$ relates active pieces to switches
by \eqref{eq:q} and $j$ is the power of the piece length in the local
squared error. We write $[u]_+=\max\{u,0\}$.
\begin{table}[!htb]
\centering
\caption{Switch exponents and leading constants for the two pairs.}\label{tab:constants}
\smallskip
\begin{tabular}{@{}lcccccc@{}}
\hline
Class & Values of $p$ & $m$ & $j$ & $\gamma$ &
$\Cstar$ for \eqref{eq:aff} & $\Cstar$ for \eqref{eq:pair}\\ \hline
$\bang$ & $\{0,1\}$ & 2 & 3 & 2 &
$(105815808/3079914925)^{1/2}$ & $9216\sqrt{35}/175$\\
$\pc$ & $[0,1]$ & 1 & 5 & $1/2$ &
$(1170450000/295795029397)^{1/4}$ & $20\sqrt7/49$\\ \hline
\end{tabular}
\end{table}

\begin{theorem}\label{thm:sharp}
For each pair and each class, $N_*(T)\sim\Cstar T^{-\gamma}$ as
$T\downarrow0$, with the parameters of Table~\ref{tab:constants}.
If $N=N(T)$ and $NT^\gamma\to\lambda\in[0,\infty]$, then
\begin{equation}\label{eq:law}
 \frac{R_N(T)}{T^9}\longrightarrow
 \rstar\left[1-\left(\frac{\Cstar}{\lambda}\right)^{j-1}\right]_+,\qquad
 \rstar=\begin{cases}
 123196597/11287019520&\text{for \eqref{eq:aff}},\\
 7/(9\cdot 2^{29})&\text{for \eqref{eq:pair}}.
 \end{cases}
\end{equation}
The right side is zero at $\lambda=0$ and $\rstar$ at $\lambda=\infty$.
The latter limit includes $R_\infty$. If $\lambda<\Cstar$, the open
negative $z$-axis is missed altogether for small $T$.
\end{theorem}

In particular, at $\lambda=\Cstar$ the conclusion is $R_N(T)=o(T^9)$.
Indeed $N_*(T)$ and $N_*(T)-1$ have the same scaled limit
$\Cstar$, but only the first puts zero in the interior.
As $T\downarrow0$, halving the time budget multiplies the minimum
switch count by a factor approaching $4$ for the two fields alone
and $\sqrt2$ for piecewise constant convex combinations.

Sections~\ref{sec:coordinates}--\ref{sec:construction} prove
Theorem~\ref{thm:orders}. Sections~\ref{sec:limits}--\ref{sec:optimal}
give the sharp bounds by controlling the cost on every word, then
matching that cost with actual pieces. Section~\ref{sec:family} gives
unbounded growth exponents as the polynomial degree varies.
Appendix~\ref{sec:affine} verifies the affine coefficients.

\paragraph{The planar criterion.}
For finitely many analytic fields and piecewise constant controls,
Petrov's normal local controllability requires that for each $T>0$
all points in some neighborhood can be steered \emph{to} zero in time
less than $T$. In the plane this holds if and only if the initial velocities
positively span the plane or one of eight types of control combinations
occurs \cite[Definition 2 and p.~963]{Pet69}. Petrov \cite[pp.~2214--2216]{Pet76}
allows self-reachability by convention and refers back to this criterion.
See \cite[p.~743]{Pet79} for proof references. Reversing paths for
$-\mathcal F$ preserves time and switch counts. The definition itself
gives no uniform count. Proposition~\ref{prop:plane} supplies it,
including a positive-time return to zero, independently of the classification.

\paragraph{Four dimensions and convexification.}
Kawski \cite[Claims 1--2]{Kaw} considers
\[
 \dot x_1=u,\qquad \dot x_2=x_1,\qquad \dot x_3=x_1^3,\qquad
 \dot x_4=x_3^2-x_2^7.
\]
For every prescribed final time and every positive amplitude bound,
Kawski obtains a neighborhood of zero using bounded measurable inputs.
For each fixed bound on the number of sign changes of the primitive
$x_1$, all sufficiently short returns to $x_1=0$ have $x_4\ge0$.
For piecewise constant inputs $x_1$ is piecewise linear, so the
piece count bounds the sign changes without equaling them in general.
See \cite[p.~7, example (5), and Section 5]{AG} for the fixed-piece
obstruction and fast-switching variations.

Write the system as $f+ug$, $|u|\le1$. The fields $f\pm g$ have full
Lie rank near zero, by $g,[g,f],h=\operatorname{ad}_g^3 f$ and
$[h,[h,f]]$ at zero. To pass to these fields, use the convexification
argument of Agrachev and Gamkrelidze \cite[pp.~2--5]{AG}.
For small $0<S<T$, let $D_S$ consist of endpoints from zero at time
$S$ with measurable inputs in $[-1,1]$. Two-field words of duration
$S$ approximate every point of $D_S$. On each cell use the fields
in proportions giving the mean control, omitting zero lengths. Freezing
the state costs $O(\delta^2)$ on a cell of length $\delta$, so Gronwall
gives convergence as the mesh tends to zero. At any $q\in\intt D_S$
the reversed fields also have full rank. By local accessibility their
positive-time words from $q$ of duration less than $T-S$ reach an open
patch in $D_S$. An approximating word from zero hits the patch.
Reversing the last leg reaches $q$ exactly. This proves two-field STLC
without controlling the piece count.

Our pairs have full Lie rank near zero by STLC and the analytic
orbit theorem \cite[Theorem 1]{AG}. The same argument with
$\cA_S^{\pc}(\infty)$ in place of $D_S$ gives
$R_\infty^{\pc}(S)\le R_\infty^{\bang}(T)\le R_\infty^{\pc}(T)$.
Taking $S=(1-\eps)T$ and then $\eps\downarrow0$ transfers the
unrestricted power law with its leading constant. The finite-budget
profile \eqref{eq:law} requires separate estimates.

\paragraph{Related manuscripts and the present estimates.}
The author's four-dimensional preprint
\href{https://hexagonmath.org/2612.04359v1}{Hexagon 2612.04359v1}
(2026) also addresses (c). For the four vertex fields in its (1.8),
Corollary~1.3 states STLC, failure of a uniform bound and the limit
$T^2\log R_\infty(T)\to-1120/9$. Proposition~5.1 there uses moment
matching on a grid to pass from two measurable inputs to vertex
fields with time to spare. The proof on p.~11 uses the orthogonality
of $s^2-s+1/6$ to $1,s$ on $[0,1]$, the same quadratic projection as
in \eqref{eq:quad} below. For $K_0$ pieces of total time $\tau$, its
cost on one long piece and its bound on the total gain require
$\tfrac5{144}(\tau/(2K_0))^5<\tau^7/28$ to reach the negative vertical
half-axis. This already implies $K_0\gtrsim\tau^{-2/5}$.

Here we work in dimension three with just two fields.
Lemma~\ref{lem:local} sums the weighted costs over the effective pieces.
Lemma~\ref{lem:mom} bounds the gain relative to this cost for all
limiting paths. Section~\ref{sec:optimal} realizes compatible offsets
at the shared nodes and recovers centered balls for each scaled budget.

For both our pairs, setting $p=(1+u)/2$ gives a drift vanishing at zero.
Theorem~1.2 of the author's manuscript
\emph{Reachable balls and finite jets for small-time local controllability
in dimension three}
(\href{https://github.com/h-lu/three-dimensional-stlc-finite-jets/blob/c4b6923bade233b60f78725af376ffcdf3c8f3fb/intro.tex#L16-L73}{commit \texttt{c4b6923}})
treats power-law balls and
finite Taylor jets with measurable cube-valued inputs and $0\le\tau\le T$.
Its order parameter measures Taylor degree. See also Jafarpour
\cite{Jaf} on perturbations. A power-law ball estimate alone gives
neither a uniform switch bound nor our optimal asymptotics.
Our proofs are independent of both manuscripts.

Beauchard and Marbach \cite[Appendix A.1]{BM} compare different control
bounds in polynomial examples. Z.~Sun's preprint
\href{https://hexagonmath.org/2612.02017v1}{Hexagon 2612.02017v1}
(2026) studies orders of endpoint variations for polynomial integrators
and constraints on smooth finite words. Our target is a whole
neighborhood at each time budget, with no smooth dependence of the
word on the target or on $T$ required.

\clearpage

\section{A curve that controls the sign of the height}\label{sec:coordinates}

Use analytic coordinates $(x,\eta,w)$ tangent to the identity, fixing
the $z$-axis pointwise, and a common change of clock
$\dd\hat t=\omega(x,\eta,w)\dd t$, where $\omega$ is analytic, positive
near zero and $\omega(0)=1$. The equations in $\hat t$ will be
\begin{equation}\label{eq:w}
 \dot x=2p-1,\qquad
 \dot\eta=p\bigl(g(x,\eta)+a(x,\eta,w)w\bigr),\qquad
 \dot w=p\bigl(H(x,\eta)+b_0(x,\eta,w)w\bigr).
\end{equation}
All functions are analytic. Such a change of clock preserves the
alphabet and the number of pieces. In either direction each constant
piece has a positive duration obtained by integration along the same
arc. On a small word from zero the two total durations are in ratio
$1+O(\hat\tau)$, where $\hat\tau$ is its duration in $\hat t$.
This follows uniformly from boundedness of the fields on a fixed ball
and the resulting $O(\hat\tau)$ displacement.

We require an analytic curve $\eta=\psi(x)$ and constants
$c,\beta,d>0$, $0<\nu<1$, $\nu_1\ne0$ such that
\begin{equation}\label{eq:speed}
\begin{aligned}
 \psi(x)&=cx^2+O(x^3),\qquad
 v(x)=g(x,\psi(x))/\psi'(x)=\nu+\nu_1 x+O(x^2),\\
 H(x,\psi(x))&=-d x^8+O(x^9),\qquad
 H_\eta(x,\psi(x))=O(x^5),\qquad H_{\eta\eta}(0,0)=2\beta .
\end{aligned}
\end{equation}
Here $v$ has a removable singularity at zero.
In particular $g(0,0)=0$ and $\kappa=g_x(0,0)=2c\nu>0$.
Work where $v$ stays strictly between $\nu/2$ and $1$, $|v'|$
is bounded away from zero, $g_x>0$ and $|\psi'(x)|\asymp|x|$.
For the two systems these coefficients are
\begin{equation}\label{eq:data}
 (c,\nu,\nu_1,\beta,d)=
 \begin{cases}
 (3/2,\,2/3,\,-17/3,\,3/2,\,369589791/1120)&\text{for \eqref{eq:aff}},\\
 (1,\,1/2,\,1/8,\,1,\,7/16)&\text{for \eqref{eq:pair}}.
 \end{cases}
\end{equation}

For \eqref{eq:pair} take $\eta=y$, $P=x^3+y^2$, $w=z-P$,
$\omega=1$, $g=x+(x+y/2)^2$. Direct differentiation gives
\[
 H=(y-x^2)^2-xy^2+x^3y+\tfrac12 y^3-\tfrac14 P^2,\qquad
 a=0,\quad b_0=x+y-P/2-w/4.
\]
Indeed $H(x,x^2+x^3/2+b x^4)=(b^2+b/2-3/8)x^8+O(x^9)$.
Substituting $\psi=x^2+x^3/2-x^4/4$ verifies \eqref{eq:speed}.
The affine calculation uses only finite matrix products and is given
in Appendix~\ref{sec:affine}.

\paragraph{Measuring time.}
Consider a word of duration $\hat\tau$ in the new clock with final
$x=0$. Set
\[
 s(\hat t)=\int_0^{\hat t} p\,d\hat t,\qquad
 L=s(\hat\tau)=\hat\tau/2,\qquad r=\max |x|\le L.
\]
View a piece with $p>0$ in the variable $s$. Such a piece will be called
active. It has constant slope $b=dx/ds=2-1/p\le1$. A piece with $p=0$
is a downward jump of $x$ in this description. In the clock $\hat t$ the
jump takes exactly its length and uses $F_-$, with $\eta,w$ unchanged.
Conversely, a segment of length $h>0$ in $s$ with constant slope
$b\le1$ uses $p=1/(2-b)$ for duration $(2-b)h$ in $\hat t$. The endpoint
class allows only $b=1$ on active pieces. With $N$ switches and $q$
active pieces, merging equal neighbors gives
\begin{equation}\label{eq:q}
 q\le N/m+1,\qquad m=2\ \text{or}\ 1
\end{equation}
for $\bang$ and $\pc$, respectively. Integrals in $s$ ignore jump instants.
We keep both one-sided values of $x$ when discussing its range.

\paragraph{A scalar comparison on the same word.}
In the rest of the proof let $y$ denote the auxiliary solution
$y'=g(x,y)$, $y(0)=0$, continuous at the jumps, where prime on a
trajectory means differentiation in $s$. Set
\[
 e=y-\psi(x),\qquad E=\beta\int_0^L e^2\dd s,\qquad
 J=\int_0^L x^8\dd s,\qquad U=\sup_{[0,L]}|w|.
\]
With constants independent of the number of pieces we have
\begin{equation}\label{eq:key}
 U\le C(E+J),\qquad
 \|\eta-y\|_\infty\le CL U,\qquad
 |w(L)-E+dJ|\le CL(E+J).
\end{equation}
Indeed $|y|\le CLr$ by Gronwall, and the difference equation for
$\eta-y$ gives the middle bound. Taylor's formula, \eqref{eq:speed}
and $|x|^5|u|\le |x|(u^2+x^8)/2$ give
\[
 |H(x,\eta)-\beta(\eta-\psi)^2+d x^8|
 \le CL\bigl((\eta-\psi)^2+x^8\bigr).
\]
With $\widetilde E=\beta\int(\eta-\psi)^2\dd s$, variation of constants
in \eqref{eq:w} along the actual solution has weight
$\exp(\int_s^L b_0\dd s')=1+O(L)$. Thus $U\le C(\widetilde E+J)$
and $|w(L)-\widetilde E+dJ|\le CL(\widetilde E+J)$. Cauchy--Schwarz
gives
\[
 |\widetilde E-E|\le C(L^{3/2}U\sqrt E+L^3 U^2)\le CL(E+U)
\]
since $U$ is bounded. Absorbing the $CLU$ term proves \eqref{eq:key}.
In particular a negative-axis endpoint requires $E\le CJ\le CL r^8$,
has depth at most $CL^9$ and satisfies $|y(L)|\le CL^{10}$.

\subsection{The cost on every word}\label{sec:roughlower}
On any active piece set
\[
 c_g(x,y)=\int_0^1 g_y(x,\psi(x)+t e)\dd t,\qquad
 M(s)=\exp\left(-\int_{\text{start}}^s c_g(x,y)\dd s'\right).
\]
Since $g(x,y)-g(x,\psi)=c_g e$, one has
\begin{equation}\label{eq:e}
 (Me)'=M\psi'(x)(v(x)-b),\qquad M=1+O(L).
\end{equation}
We will use the elementary estimate
\begin{equation}\label{eq:lin}
 \int_I f^2\ge u^2 h^3/12
 \quad\text{if } |I|=h,\quad |f'|\ge u
 \ \text{with fixed sign}.
\end{equation}
It follows by integrating $(f(t)-f(s))^2\ge u^2(t-s)^2$ on $I^2$ and
dropping the squared mean.

\begin{lemma}\label{lem:coarse}
For every return to $x=0$ with $r>0$ one has
\[
 E\ge c_0\, r^{j+2}/q^{j-1}
\]
with $j=3$ for endpoint controls and $j=5$ for arbitrary piecewise
constant amplitudes.
\end{lemma}
\begin{proof}
If $x$ attains $r$, the portions with positive slope cover the band
$[r/2,r]$ on the way out. If it attains $-r$, use $[-r,-r/2]$ on the
way back. Downward jumps cannot replace these increasing crossings.
The positive lengths in $x$ of the clipped segments thus sum to at least
$r/2$, with at most $q$ terms.

On a clipped segment of $x$-length $\ell$, the length in $s$ is at
least $\ell$. If $b=1$, the right side of \eqref{eq:e} has fixed
sign and modulus at least $c_1 r$. This costs at least
$c_2 r^2\ell^3$ by \eqref{eq:lin}. For $0<b\le1$, on the first or
the last quarter in $x$ we have $|v-b|\ge c_3\ell$ with constant sign,
by strict monotonicity, the lower bound on $|v'|$ and comparison
with the midpoint value. The cost there
is at least $c_4 r^2\ell^5$. Summing and using convexity proves the claim.
\end{proof}

For a negative-axis endpoint $r>0$, since $r=0$ forces $y=\eta=w=0$.
Combining the lemma with \eqref{eq:key} gives
\begin{equation}\label{eq:scale}
 q^{j-1}L r^{6-j}\ge c_5,\qquad
 q\ge c_6 L^{-\gamma},\qquad \gamma=(7-j)/(j-1).
\end{equation}
This excludes \emph{every} fixed switch budget for all sufficiently
small times. If $N T^\gamma$ stays bounded on a sequence of words
ending on the negative axis in time less than $T$, then
$r\asymp L\asymp T$ and $q\asymp L^{-\gamma}$.

\subsection{Converting a negative endpoint into a ball}\label{sec:close}
\begin{lemma}\label{lem:close}
Given any $0<\eps<1$, three more endpoint pieces from $(0,\eta_0,-B)$
in the new coordinates cover the original ball $B(0,(1-\eps)B)$ in
time at most $C_\eps B^{1/5}$ as $B\downarrow0$ and
$\eta_0=o(B^{2/5})$.
\end{lemma}
\begin{proof}
Put $\sigma=B^{1/5}$ and scale $(x,\eta,w,\hat t)$ by
$(\sigma,\sigma^2,\sigma^5,\sigma)$, respectively. By
\eqref{eq:speed} and Taylor expansion in $\eta-\psi$, the scaled fields
extend smoothly through $\sigma=0$, where in coordinates $(X,Y,W)$
they become
\[
   (-1,0,0),\qquad (1,\kappa X,\beta(Y-cX^2)^2).
\]
Start at $(0,0,-1)$ and use $+,-,+$ for scaled durations
$A,D,C$. Then $X=A-D+C$ and
$Y=\kappa(A^2+X^2-(A-D)^2)/2$. Along the family
$(A,D,C)=(a,2a,a)$ the terminal horizontal point is zero, and
$Y=\kappa X^2/2$ on the two positive pieces. Thus
\[
 W_{\rm end}=-1+\tfrac25\beta(c-\kappa/2)^2 a^5 .
\]
The horizontal determinant in $(D,C)$ is $\kappa a$ and the vertical
derivative along this family is positive for $a>0$, since
$\kappa/2=c\nu<c$. The endpoint map is regular. The inverse function
theorem with parameters $\sigma,\eta_0/\sigma^2$ and compactness give
a uniform open tube around the scaled segment $X=Y=0$,
$-1+\eps/2\le W\le 1$, with bounded positive durations for small
parameters. In the specified original ball $X,Y=o(1)$ and
$W=z/B+O(B)$ uniformly, since the change of coordinates is tangent to
the identity. The clock factor stays bounded away from zero. This proves
the assertion.
\end{proof}

The fixed center matters. Starting instead at zero, the same scaled
map is regular at $(a,2a,a)$ for fixed $a>0$, now at positive height.
Its image contains a fixed open ball in scaled coordinates for small
$\sigma$. Taking $\sigma$ to be a sufficiently small multiple of $T$
keeps the total time below $T$. The inverse scaling and the locally
bi-Lipschitz chart give an off-center ball of radius $c_1T^5$ with
only two switches.

\section{Finite words that attain the two orders}\label{sec:construction}
We construct endpoints with $x=0$ and $w<0$. In this section and
Section~\ref{sec:optimal}, $L_0$ denotes the prescribed duration of
the reference arcs in active time. The actual active duration is
$L=\hat\tau/2$ as before. Only the nodes come from the reference
arcs. We join them by finite words, first matching $x$ and the auxiliary
$y$ and then using \eqref{eq:key} to control the true $\eta$.

\paragraph{The two arcs.}
Solve $x_*'=v(x_*)$ forward from $x_*(0)=0$ and backward from
$x_*(L_0)=0$. At a unique intermediate time $s_0$ the two values have
equal $\psi$, by strict increase of $\psi$ on the forward arc and
strict decrease along the backward solution read in increasing time.
Use the first solution up to $s_0$ and the second thereafter, with one
downward jump between them. Set $y_*=\psi(x_*)$. Then $y_*'=g(x_*,y_*)$
on the arcs. From \eqref{eq:speed},
\begin{equation}\label{eq:tent}
 s_0/L_0\to 1/2,\qquad |x_*(L_0t)|/L_0\longrightarrow
 Q_\tri(t)=\nu\min(t,1-t)
\end{equation}
uniformly on $[0,1]$ for the second limit, including both jump values.
In fact the two solutions are $\nu s+O(L_0^2)$ and $\nu(s-L_0)+O(L_0^2)$,
and matching their heights gives $s_0=L_0/2+O(L_0^2)$.

Divide each arc into intervals of length $h$ comparable to $L_0/q$,
with $q$ intervals in all. Write $x_i,x_{i+1}$ for the endpoints
on one interval and $y_i=\psi(x_i)$. We give two constructions.

\paragraph{Endpoint pieces.}
Starting at $x_i$, move left using $F_-$ to some
$\xi\in[x_{i+1}-h,x_i]$, use $F_+$ for duration $h$ in $\hat t$, then move left to
$x_{i+1}$. Choose $\xi$ so that the final $y$ is $y_{i+1}$. At the
lower choice the line $\xi+u$ lies below $x_*(s_i+u)$ except at the
right endpoint. At the upper choice it lies above except at the left
endpoint, since $v<1$. The scalar equation for $y$ and $g_x>0$ give
strict bracketing, hence an interior choice. During the active piece
$x-x_*=O(h)$, $y-y_*=O(h^2)$ and $e=O(L_0h)$. These estimates follow
from the slope bound and the scalar difference equation. Merge adjacent
negative pieces, including the middle jump. There are at most $2q+1$
pieces, and $E\le C L_0^5/q^2$.

\paragraph{Constant amplitudes in the interval.}
Join $x_i$ to $x_{i+1}$ by one constant slope $b$ in active time.
Take $b$ between the minimum and maximum of $v$ on the interval in
$x$. For the extreme choices, \eqref{eq:e} gives opposite signs of
the final $e$, since $\psi'$ has one sign on each arc. By continuity
one choice gives $e=0$ at the end. Then
$|v-b|\le Ch$, the actual active duration is
$\ell=h(1+O(h))$, and $|e|\le CL_0h^2$ by \eqref{eq:e}. There are
$q+1$ pieces including the jump and $E\le C L_0^7/q^4$.
Thus $L=L_0(1+o(1))$ in this construction and $L=L_0$ in the endpoint
construction. In both cases $E,J$ are integrated over the actual word.

\paragraph{Conclusion of Theorem~\ref{thm:orders}.}
In both constructions $x$ and the auxiliary $y$ return to zero.
The duration in $\hat t$ is twice the actual active time. Also
$J/L_0^9\to\int_0^1 Q_\tri^8\dd t>0$ as $L_0\to0$ and $q\to\infty$,
by \eqref{eq:tent} and the $O(h)$ displacement on each interval,
whose relative length change tends to zero.
Take $q=\lceil M_0 L_0^{-\gamma}\rceil$ with $M_0$ large and fixed.
Then \eqref{eq:key} gives $w=-B$ with $B\asymp L_0^9$ and
$|\eta|\le CL_0^{10}=o(B^{2/5})$ at the end. For $L_0=T/4$,
Lemma~\ref{lem:close} with $\eps=1/2$ fits in the remaining time, since
$B^{1/5}=o(T)$. It gives a ball by actual positive-time words.
The lower bounds follow from \eqref{eq:scale}, and
\eqref{eq:key} bounds the inradius above. This completes the proof.
\hfill$\square$

\section{Sharp lower bounds for the switch count}\label{sec:limits}
We now prove Theorem~\ref{thm:sharp}. Put $\alpha=2/j$ and
\[
 \astar=\int_0^1 Q_\tri^\alpha\dd t
       =\frac{(\nu/2)^{\alpha}}{1+\alpha},\qquad
 \bstar=\int_0^1 Q_\tri^8\dd t=\frac{(\nu/2)^8}9 .
\]
Write
\begin{equation}\label{eq:k}
 k_1=2c(1-\nu),\qquad k_2=2c\nu\nu_1,\qquad
 K=\begin{cases}
   \beta k_1^2/12& (j=3),\\
   \beta k_2^2/720& (j=5).
 \end{cases}
\end{equation}
Two effects determine the sharp constants. A horizontal return with
negative height must nearly satisfy $y=\psi(x)$ in active time.
On each constant piece, the deviation from this curve has an
unavoidable linear or quadratic part.

\subsection{A moment inequality for limiting curves}
\begin{lemma}\label{lem:mom}
For any sequence of negative-axis endpoints with $L\to0$, after passage
to a subsequence there is a nonnegative $\nu$-Lipschitz function
$Q$ on $[0,1]$ vanishing at the ends such that
\[
 \int_0^1 |x(Lt)/L|^{p_0}\dd t\longrightarrow\int_0^1 Q^{p_0}\dd t
 \quad\text{for all }p_0>0.
\]
Writing $A=\int_0^1 Q^\alpha\dd t$ and $B=\int_0^1 Q^8\dd t$,
one has
\begin{equation}\label{eq:mom}
 B\le \bstar,\qquad B\le \bstar(A/\astar)^j.
\end{equation}
If $NT^\gamma$ stays bounded, then $B>0$.
\end{lemma}
\begin{proof}
Let $X(t)=x(Lt)/L$, $Y(t)=y(Lt)/(c L^2)$. The functions $Y$ are continuous
and uniformly Lipschitz, with $Y'=2\nu X+O(L)$ almost everywhere.
By \eqref{eq:key}, $E=O(L^9)$, so
$\|Y-X^2\|_{L^2(0,1)}=O(L)$, using $\psi(x)=cx^2+O(x^3)$.
Extract a uniformly convergent subsequence of $Y$. Its limit is
nonnegative, say $Q^2$ with $Q$ continuous. Thus $|X|\to Q$ in measure
and in every finite positive moment by boundedness. In the limit,
$|Q^2(b)-Q^2(a)|\le 2\nu\int_a^b Q\dd t$. Consequently
$|(Q^2)'|\le 2\nu Q$ almost everywhere. Applying this to
$\sqrt{Q^2+\zeta}$ and letting $\zeta\downarrow0$ gives the Lipschitz
bound. Both endpoint values vanish since $y(0)=0$ and $y(L)=O(L^{10})$. If $NT^\gamma$ is bounded, the
increasing crossings from Lemma~\ref{lem:coarse} and $b\le1$ give
$J\ge c_0 r^9$, and $r\asymp L$ by \eqref{eq:scale}.

We have $Q\le Q_\tri$, proving the first inequality. Let $R=\max Q>0$
(the zero case is immediate). For each continuous $f\ge0$,
\[
 \int_0^1 f(Q(t))\dd t\ge(2/\nu)\int_0^R f(u)\dd u .
\]
Indeed apply the chain rule to a primitive of $f$ before and after a
maximum, using $|Q'|\le\nu$. Put $h=2R/\nu$ and
$s=A/R^\alpha-h/(1+\alpha)$. Apply this inequality to
$(u/R)^\alpha$, $1-(u/R)^\alpha$ and
$(u/R)^\alpha-(u/R)^8$ on $[0,R]$. It gives
\[
 0\le s\le1-h,\qquad B/R^8\le h/9+s.
\]
With $t=s/h$ one has $h\le1/(1+t)$, so
\[
 \frac{B/\bstar}{(A/\astar)^j}
 \le h^{7-j}\frac{1+9t}{(1+(1+\alpha)t)^j}
 \le \frac{1+9t}{(1+t)^{7-j}(1+(1+\alpha)t)^j}\le1 .
\]
The denominator has nonnegative coefficients and linear coefficient
$7-j+j(1+\alpha)=9$.
\end{proof}

\subsection{The optimal local cost}
The second derivative version of \eqref{eq:lin} is
\begin{equation}\label{eq:quad}
 \int_I f^2\ge u^2 h^5/720
 \quad\text{if } |I|=h,\quad |f''|\ge u
 \ \text{with fixed sign}.
\end{equation}
On $[0,h]$ integrate twice by parts against
$\varphi(t)=t^2(h-t)^2$ and use Cauchy--Schwarz, since
$\int\varphi=h^5/30$ and $\int(\varphi'')^2=4h^5/5$.
Equality is attained by $(u/2)((t-h/2)^2-h^2/12)$.

\begin{lemma}\label{lem:local}
Along a subsequence as in Lemma~\ref{lem:mom} with $NT^\gamma$ bounded,
\begin{equation}\label{eq:local}
 \liminf_{L\to0}\frac{q^{j-1} E}{L^{j+2}}\ge K A^j .
\end{equation}
\end{lemma}
\begin{proof}
Fix $0<\delta<1/4$. We will keep whole active pieces on which
$|x|\ge\delta L$ and discard a negligible part of the moment above
$2\delta L$. This avoids increasing the number of pieces.

First, the maximum $s$-length of a piece with $\nu/2\le b\le1$ is $o(L)$.
Otherwise a segment spans an $x$-interval of length at least $a_0L$,
on a subsequence with some fixed $a_0>0$. A subinterval of comparable
length has $|x|\ge a_1 L$ and constant sign. As in the proof of
Lemma~\ref{lem:coarse}, on one quarter of that subinterval
$|v-b|\ge a_2 L$ with fixed sign. Equations \eqref{eq:e}
and \eqref{eq:lin} force $E\ge a_3 L^7$, contradicting $E=O(L^9)$.

In the endpoint class all active pieces have $b=1$. Keep those
meeting $|x|\ge2\delta L$. Each has $|x|\ge\delta L$ throughout for
small $L$. Write $\xi_I$ for the midpoint value of $x$ on a kept
piece $I$ of length $h_I$. By \eqref{eq:e},
$(Me)'=-k_1\xi_I+o(L)$ uniformly. Thus by \eqref{eq:lin} its cost is at least
$(1-o(1))K\xi_I^2 h_I^3$.

In the interval class fix also $0<\zeta<\delta/100$.
On pieces with $b\in[\nu/2,1]$ meeting $|x|\ge2\delta L$, keep those
on which $|v(x)-b|\le\zeta L$ somewhere. On each such piece,
$|x|\ge\delta L$ and $|v-b|\le\zeta L+o(L)$ throughout. Differentiating
\eqref{eq:e} in $s$ gives
\[
 (Me)''=M\bigl((b\psi''-c_g\psi')(v-b)+b\psi'v'\bigr)
       =k_2\xi_I+O(\zeta L)+o(L).
\]
Here $b=\nu+O(L)$ and $\psi'=2cx+O(x^2)$. Taking $\zeta/\delta$
sufficiently small, \eqref{eq:quad} gives a cost at least
\[
 (1-O(\zeta/\delta)-o(1))\,K\xi_I^2 h_I^5.
\]
The discarded portions with $|x|\ge2\delta L$ lie on pieces with
$|v-b|\ge\zeta L$ there, including all pieces with $b<\nu/2$.
On each such portion \eqref{eq:e} has fixed derivative sign and
modulus at least $c_0\delta\zeta L^2$. There are at most $2q$ portions
because $x$ is affine on each active piece. By \eqref{eq:lin} and
Hölder's inequality their total length is at most
\[
 C_{\delta,\zeta}\,q^{2/3}(E/L^4)^{1/3}=O_{\delta,\zeta}(L^{4/3})=o(L),
\]
using $q=O(L^{-1/2})$. This argument permits arbitrarily negative
slopes and constant $x$.

In both classes the retained pieces satisfy
\[
 \liminf L^{-1-\alpha}\sum_I |\xi_I|^\alpha h_I
 \ge A-(2\delta)^\alpha
\]
by the uniform $o(L)$ oscillation and the preceding discarded-length
bound. Since
$\sum_I \xi_I^2 h_I^j\ge q^{1-j}(\sum_I|\xi_I|^\alpha h_I)^j$,
first letting $\zeta\downarrow0$ where applicable and then
$\delta\downarrow0$ proves \eqref{eq:local}.
\end{proof}

\subsection{Consequences of the two inequalities}\label{sec:necessary}
To compute the constants in Theorem~\ref{thm:sharp}, set
\begin{equation}\label{eq:constants}
 \mu_*=\left(\frac{K\astar^j}{d\bstar}\right)^{1/(j-1)},\quad
 \Cstar=m\,2^\gamma\mu_*,\qquad \rstar=d\bstar/2^9 .
\end{equation}
For negative-axis endpoints with $NT^\gamma\to\lambda$, first take
a subsequence realizing $\limsup(-z/T^9)$, then apply Lemma~\ref{lem:mom}.
If $\lambda<\infty$, \eqref{eq:q}, \eqref{eq:scale} and $2L\le(1+O(T))T$
give $\lambda>0$ and, on a further subsequence,
$qL^\gamma\to\mu\in(0,\lambda/(m2^\gamma)]$.
By \eqref{eq:key}, \eqref{eq:local} and \eqref{eq:mom},
\[
 0\le\limsup\frac{-z}{L^9}
 \le d B-K A^j/\mu^{j-1}
 \le d B \left(1-(\mu_*/\mu)^{j-1}\right).
\]
As $B>0$, necessarily $\mu\ge\mu_*$, hence $\lambda\ge\Cstar$.
Using $B\le\bstar$ and $L\le(1+O(T))T/2$ gives the upper bound in
\eqref{eq:law}. For an unrestricted budget one just drops $E$ in
\eqref{eq:key} and uses $B\le\bstar$ after taking a subsequence.
These are bounds on \emph{all} negative-axis endpoints, so they apply
to the inradius without assuming that any extremum is attained.

\section{Words attaining the constants}\label{sec:optimal}
Fix $\mu>0$ and take integers $q$ with $q L_0^\gamma\to\mu$ for the
reference arcs of Section~\ref{sec:construction}. Let $\rho$ be a
positive Lipschitz density of integral one on $[0,1]$. Divide the two
arcs into numbers of intervals adding to $q$, rounding their masses
under $\rho(s/L_0)\dd s/L_0$ times $q$ to within one. Within each arc use
equal masses. The lengths $h_i$ then satisfy, uniformly,
\begin{equation}\label{eq:mesh}
 h_i=\frac{L_0}{q\rho(t)}(1+o(1))\qquad (L_0t\in I_i).
\end{equation}
Write $\bar x_i$ for the reference midpoint value on $I_i$.
We prove that actual words of at most $m q+O(1)$ switches and
time $2L_0(1+o(1))$ can return to $x=y=0$ in the auxiliary system with
\begin{equation}\label{eq:attain}
 \frac{J}{L_0^9}\longrightarrow\bstar,\qquad
 \frac{E}{L_0^9}\longrightarrow
 \frac{K}{\mu^{j-1}}\int_0^1\frac{Q_\tri(t)^2}{\rho(t)^{j-1}}\dd t .
\end{equation}

\subsection{Endpoint pieces}
Use the endpoint construction of Section~\ref{sec:construction}.
On an interval of length $h=h_i$ let $u$ be the local active time and
write $\Delta x=x-x_*$, $\Delta y=y-y_*$. The difference equation
\[
 (\Delta y)'=(\kappa+O(L_0))\Delta x+O(1)\Delta y
\]
and $\Delta y(0)=\Delta y(h)=0$, $|\Delta y|=O(h^2)$ give
$\int_0^h\Delta x\dd u=O(L_0h^2)$. Since
$(\Delta x)'=1-\nu+O(L_0)$,
\[
 \Delta x=(1-\nu)(u-h/2)+O(L_0h),\qquad
 e=-k_1\bar x_i(u-h/2)+O(L_0^2h+h^2).
\]
Thus the cost per interval is $K\bar x_i^2 h^3+o(L_0^2h^3)$
uniformly. This centers the linear term at the midpoint.

\subsection{Constant amplitudes in the interval}
The cost in \eqref{eq:quad} is smallest when the quadratic has mean
zero. To realize this with consecutive pieces, keep the reference $x$
nodes and prescribe a small common displacement at each shared $y$ node.
At an interior node $s_i$ of either arc set
\begin{equation}\label{eq:node}
 D_i=\frac{k_2 x_i}{12}\left(\frac{L_0}{q\rho(s_i/L_0)}\right)^2,\qquad
 y_i=\psi(x_i)+D_i .
\end{equation}
Take $D_i=0$ at the two ends of each arc. In particular the central
downward jump matches $y$ exactly.

For an interval of length $h$ and $R_i=\max(|x_i|,|x_{i+1}|)$ one
has $|D_i|+|D_{i+1}|\le C R_i h^2$ by \eqref{eq:mesh}. A constant
slope $b=v(\bar x_i)+O(h)$ joins the prescribed nodes. Indeed try
$b=v(\bar x_i)\pm M_0h$ with $M_0$ large and fixed. In the variable $x$,
\eqref{eq:e} becomes
\[
 (Me)_x=M\psi'(x)(v(x)/b-1).
\]
The integral on the interval has opposite signs for these two trials,
and modulus at least $c_0 M_0 R_i h^2$ because $\psi'$ has one sign
and $\int_{x_i}^{x_{i+1}}|\psi'|\dd x\ge c_1 R_i h$.
For large $M_0$ this dominates the prescribed displacements, including
the bounded factor $M$. The scalar flow depends continuously on $b$,
so an intermediate slope works. All trials are between zero and one
for small $L_0$. Their total active length is $O(L_0)$, justifying the
uniform bounds on $M$ also during shooting.

The actual length $\ell=(x_{i+1}-x_i)/b$ is $h(1+O(h))$.
Equation \eqref{eq:e} gives $|e|\le C L_0 h^2$. For the local active
time $u\in[0,\ell]$, differentiation gives
\[
 e''=k_2\bar x_i+O(L_0^2+h)=k_2\bar x_i+o(L_0).
\]
Indeed the formula for $(Me)''$ used in Lemma~\ref{lem:local} applies
with $|v-b|=O(h)$, and $c_g'=O(1)$, $e'=O(L_0h)$.
On every interval except the at most four touching arc ends, the two
endpoint displacements both equal $k_2\bar x_i\ell^2/12+o(L_0h^2)$ by
\eqref{eq:mesh}--\eqref{eq:node}. Subtracting the quadratic with
these leading boundary values and integrating the second derivative
error twice gives, uniformly,
\[
 e(u)=\frac{k_2\bar x_i}{2}
 \left((u-\ell/2)^2-\ell^2/12\right)+o(L_0h^2).
\]
The cost is $K\bar x_i^2h^5+o(L_0^2h^5)$. Each exceptional interval
costs at most $C L_0^2h^5$, hence their combined contribution is $o(L_0^9)$.
Changing $p$ at a shared node counts as a switch between the two
adjacent pieces. Their common displacement requires no intervening
correction piece.

\subsection{Summation and recovery of balls}
On each side of the jump, compare each active piece with its reference
interval at equal fractions of local active time. Then $x-x_*=O(h_i)$
and $\ell_i/h_i=1+o(1)$ uniformly, where $\ell_i$ is the actual
active length. Thus $L/L_0\to1$. This gives the first limit in
\eqref{eq:attain} by \eqref{eq:tent}. Summing the local costs using
\eqref{eq:mesh} gives
\[
 E=\frac{K L_0^{j+2}}{q^{j-1}}
 \left(\int_0^1 Q_\tri^2\rho^{1-j}\dd t+o(1)\right).
\]
Here $L_0^{j+2}/q^{j-1}\sim L_0^9/\mu^{j-1}$. Hölder's inequality gives
$\int Q_\tri^2\rho^{1-j}\ge\astar^j$. The normalized densities
proportional to $(Q_\tri+\zeta)^\alpha$ are positive and Lipschitz for
fixed $\zeta>0$ and give convergence to $\astar^j$ by dominated convergence.
All estimates above use a fixed density before taking $L_0\downarrow0$.
The squared-error factors $1/12,1/720$ and the density powers
$2/3,2/5$ also occur for splines of orders one and two with variable
knots \cite[(1.1), (3.3) and Theorem 2]{BS}. In that problem the
approximated function is prescribed. Here the path must satisfy the
moment constraint and the nodes must be joined by actual flows.

Let $\lambda>\Cstar$, possibly infinite. Fix a small $\eps>0$ and set
$L_0=(1-\eps)T/2$. Choose
\[
 \mu_*<\mu<\frac{\lambda(1-\eps)^\gamma}{m2^\gamma}.
\]
By \eqref{eq:key} and \eqref{eq:attain}, taking the density sufficiently
close to optimal gives $w=-B_{L_0}<0$ with $|\eta|=O(L_0^{10})$ and
$B_{L_0}/L_0^9$ converging to a value arbitrarily close to
$d\bstar-K\astar^j/\mu^{j-1}>0$.
Including the three final pieces of Lemma~\ref{lem:close}, we use at
most $2q+3$ switches for $\bang$ and $q+3$ for $\pc$.
In each case $mq+3<N$ for small $T$ by the choice of $\mu$.
The total time is $2L_0(1+o(1))+O_\eps(B_{L_0}^{1/5})<T$.
Since $\eta=o(B_{L_0}^{2/5})$, that lemma gives radius $(1-\eps)B_{L_0}$. Taking the supremum over the
fixed densities and over $\mu$ in the indicated range, and then letting
$\eps\downarrow0$, gives the lower bound in \eqref{eq:law}. At and
below the threshold the upper bound already determines the limit.
For every $\lambda>\Cstar$ the limiting radius divided by $T^9$ is
positive, whereas below $\Cstar$ even the negative axis is missed by
Section~\ref{sec:necessary}. Applying these facts with $\lfloor(\Cstar-\delta)T^{-\gamma}\rfloor$
and $\lceil(\Cstar+\delta)T^{-\gamma}\rceil$ for $0<\delta<\Cstar$,
then letting $\delta\downarrow0$, proves the asserted asymptotic for
$N_*(T)$ and completes Theorem~\ref{thm:sharp}.
\hfill$\square$

\section{Arbitrarily high powers with two polynomial fields}\label{sec:family}
The growth exponents have no universal upper bound if the polynomial
degree is allowed to vary. For an integer $k\ge4$ keep just the pair
\begin{equation}\label{eq:degrees}
 F_-=(-1,0,0),\qquad F_+=\bigl(1,x+x^2,(y-x^2)^2-x^{2k}\bigr).
\end{equation}
The integer is fixed before the time budget is chosen.

\begin{cor}\label{cor:degrees}
For \eqref{eq:degrees} one has
\[
 N_{\bang}(T)\sim C_{\bang}T^{-(k-2)},\qquad
 N_{\pc}(T)\sim C_{\pc}T^{-(k-3)/2}.
\]
The law \eqref{eq:law} holds with denominator $T^{2k+1}$, with
$m,j$ as before and
\[
 \gamma=\frac{2k-j-1}{j-1},\quad
 K=\begin{cases}1/12&(j=3),\\1/2880&(j=5),\end{cases}\qquad
 \astar=\frac{4^{-2/j}}{1+2/j},\quad
 \bstar=\frac{4^{-2k}}{2k+1}.
\]
Here $\Cstar=m2^\gamma(K\astar^j/\bstar)^{1/(j-1)}$ and
$\rstar=\bstar/2^{2k+1}$.
\end{cor}
\begin{proof}
Use the original coordinates and clock. Now $\psi=x^2$, $v=(1+x)/2$
and $z=E-J$ exactly, with $E=\int e^2\dd s$ and $J=\int x^{2k}\dd s$.
Lemma~\ref{lem:coarse} is unchanged. For negative-axis endpoints it gives
$q^{j-1} L r^{2k-j-2}\ge c_0$. This yields the indicated exponents and
again $r\asymp L\asymp T$ when $NT^\gamma$ stays bounded. The scaled
last component of $F_+$ in Lemma~\ref{lem:close} is
$(Y-X^2)^2-\sigma^{2k-4} X^{2k}$, with the same limiting regular return.

For the moment estimate in Lemma~\ref{lem:mom}, use $2k$ in place of
eight. Then $J\ge c_0 r^{2k+1}$, $B/R^{2k}\le h/(2k+1)+s$ and
\[
 \frac{B/\bstar}{(A/\astar)^j}
 \le\frac{1+(2k+1)t}
 {(1+t)^{2k-1-j}(1+(1+\alpha)t)^j}\le1.
\]
The linear coefficients agree. In Lemma~\ref{lem:local} the bound
$E=O(L^{2k+1})$ still gives maximum length $o(L)$ for pieces with
$b\ge\nu/2$. In the interval class the discarded length above
$2\delta L$ is $O_{\delta,\zeta}(q^{2/3}(E/L^4)^{1/3})
=O_{\delta,\zeta}(L^{k/3})=o(L)$. Thus the same local inequality
holds with $k_1=1$, $k_2=1/2$ in \eqref{eq:k}.

The mesh and shooting in Section~\ref{sec:optimal} use only the
horizontal equations. All local errors there are uniform as
$\max h_i/L_0\to0$. Their sums are $o(L_0^{j+2}/q^{j-1})$ and now
$L_0^{j+2}/q^{j-1}\sim L_0^{2k+1}/\mu^{j-1}$. This gives both limits
in \eqref{eq:attain} with denominator $L_0^{2k+1}$ and the displayed
constants. The closing time is $O(L_0^{(2k+1)/5})=o(L_0)$.
The argument of Section~\ref{sec:necessary} and the final passage to
balls in Section~\ref{sec:optimal} prove the assertions.
\end{proof}

\appendix

\section{An independent example with four modes}\label{sec:four}
For the literal finite-family question there is a short alternative.
The four fields are
\[
 (\epsilon,\delta,12x^2-80y^4),\qquad
 \epsilon,\delta\in\{-1,1\}\ \text{independently}.
\]
A return to $x=y=0$ at time $\tau>0$ with at most $N$ switches requires $N\ge1$ and
\begin{equation}\label{eq:four}
 12\int_0^\tau x^2\dd t\ge\tau^3/N^2,\qquad
 80\int_0^\tau y^4\dd t\le\tau^5 .
\end{equation}
Indeed $|y|\le\min(t,\tau-t)$. On a piece of length $h$ and midpoint
value $m_x$, the first integral including its factor $12$ contributes
$h^3+12hm_x^2$, which is $4h^3$ on the first and last pieces.
Give these two weight $1/2$ and all others weight $1$. The weights
sum to at most $N$, so Jensen applied to $\sum_i w_i(h_i/w_i)^3$
gives the first inequality. Hence a negative-axis point requires $N>1/T$.

For odd $n\ge3$, let $x$ run at unit speed from zero through the $n$
alternating extrema $\pm\tau/(2n)$ starting positive and back to zero.
Let $y=\min(t,\tau-t)$. Its turn coincides with one of the $x$ turns.
Both bounds in \eqref{eq:four} are equalities with $N=n$.
At $\tau=1/n$ the height $\tau^3/n^2-\tau^5$ vanishes with derivative
$-2/n^4$. The first two durations give independent horizontal derivative
columns $(1,1),(-1,1)$. Thus the endpoint map has rank three there.
If $T>1/n$, all sufficiently small changes of the positive durations
are allowed. Taking the least odd $n>1/T$ proves
\[
 1/T<N_*(T)\le 1/T+2 \qquad(0<T\le1/2).
\]
This alone answers question (c). For comparison, if one permits
the entire square of horizontal velocities, one switch suffices.
Take $(a,1),(-a,-1)$ for equal durations $\tau/2$.
The height is $a^2\tau^3-\tau^5$. Fix $0<a<\min(1,T)$ and set
$\tau=a$. Dilation has nonzero vertical derivative, while varying
the first duration and the first horizontal speed of the first piece
gives independent horizontal columns. These two arcs use interior
first speeds and are unavailable in the four-mode problem.

\subsection*{The exact threshold, including even budgets}
For completeness put
\[
 D_N=
 \begin{cases}
 N,&N\text{ odd},\\[2pt]
 1+\dfrac{(N-1)^2-1}{\sqrt{(N-1)^2+1}},&N\text{ even}.
 \end{cases}
\]
For each $N\ge2$ the condition for the origin to be interior is exactly
$T>1/D_N$. For every $T>0$ the minimum is the first $N\ge2$ with
$D_N>1/T$.

At most two pieces cannot give interior. Over any horizontal point
off both diagonals each possible word of length two fixes the two
durations, allowing only finitely many heights. A horizontal return
with at most three pieces uses only one diagonal, since the total
duration on each vertex must equal that on its opposite. Thus
$|x|=|y|$, with one or two triangular excursions of lengths $\tau_i$.
The height is $\sum_i\tau_i^3(1-\tau_i^2)$, nonnegative if $T\le1$.
For $T>1$ start with velocities $(1,1),(-1,-1)$ for time $1/2$ each,
a return to zero. Append either $(1,-1)$ or $(-1,1)$ with base
duration zero. Both signed endpoint maps are regular there, by the
dilation derivative $-2$ and horizontal independence. Near zero choose
the map for which the last duration is $|x-y|/2$, omitting the piece
if it vanishes. The first two durations stay positive and total time
stays below $T$. This proves the case $N=2$.

For larger budgets scale the horizontal path to duration one by dividing
both positions and time by $\tau$. Set
$U=12\int_0^1 x^2\dd t$, $V=80\int_0^1 y^4\dd t$ in these units.
The original height is $\tau^3 U-\tau^5 V$.
For even $N\ge4$ we maximize $\sqrt{V/U}$ among horizontal returns.
For $s\ge1$ let $P(s)=(s^2-1)/\sqrt{s^2+1}$.
Since $P'(s)=s(s^2+3)/(s^2+1)^{3/2}>1$, the function $s-P(s)$
decreases strictly. Thus $s-P(s)\le3-P(3)<1/2$ for $s\ge3$
and $D_N>N-1/2$.
If $x$ has fewer than $N$ turns, \eqref{eq:four} applied to its own
pieces gives $\sqrt{V/U}\le N-1$. We may therefore assume $x$ turns
at every switch, initially increasing after a reflection. Denote the
piece lengths by $h_0,\ldots,h_N$ and the signs of $\dot y$ by
$\delta_0,\ldots,\delta_N$.

If $\delta_0=\delta_N$, put $h=\min(h_0,h_N)\le1/4$. The first and last
excursions of $y$ from zero have opposite signs and each lasts at least
$2h$. Every excursion therefore has length at most $1-2h$.
Summing the fifth powers of their lengths gives $V\le(1-2h)^4\le(1-h)^3$.
Jensen on all pieces except the shorter end piece gives
$U\ge(1-h)^3/(N-1/2)^2$, whence $\sqrt{V/U}\le N-1/2$.

Suppose $\delta_0=-\delta_N$. Write $p_i=(-1)^{i-1}x(t_i)$ at the
successive $x$ turns, $1\le i\le N$. The first and last $p_i$ are
positive. If an interior $p_i\le0$, the two adjacent pieces stay on
one side of $x=0$. Each then contributes at least $4h_k^3$ to $U$,
so both can receive weight $1/2$ and $U\ge 1/(N-1)^2$.
It remains to consider $p_i>0$ throughout. Then
\[
  \sum_i p_i=1/2,\qquad U=8\sum_i p_i^3,\qquad
  \sum_i(\delta_{i-1}+\delta_i)p_i=0 .
\]
The first and third formulas follow by summing the lengths
$h_i=p_i+p_{i+1}$ with $p_0=p_{N+1}=0$. The second follows by
integrating between consecutive extrema.

There are $M$ turns at which $\delta$ changes, with $M$ odd, and
$A,B$ turns with two positive or two negative adjacent signs respectively.
The last two groups have equal sums of $p_i$. Their total size
$s=A+B=N-M$ is odd. Both groups are nonempty.
Writing $R=(8/(A^{-2}+B^{-2}))^{1/2}$, Jensen within the three groups
and then between them gives, for $a$ the sum in the changing group,
\[
 U\ge8\left(\frac{a^3}{M^2}+
                  \frac{(1/2-a)^3}{R^2}\right)
 \ge\frac{1}{(M+R)^2}.
\]
At fixed odd $s$ convexity gives $R\le P(s)$, with equality when
$|A-B|=1$. Thus $M+R\le N-s+P(s)\le D_N$.

Equality is attained with the only change of $\delta$ at turn $N/2$,
from positive to negative. Take the changing $p_i$ equal to
$1/(2D_N)$ and distribute $P(N-1)/(4D_N)$ equally within each of the
other two groups, as the total for each group. The lengths are positive,
$y$ is the tent, $V=1$ and $U=D_N^{-2}$. At $\tau=1/D_N$ the dilation
derivative of the height is nonzero and the first two horizontal
velocities are independent. The same rank argument proves sufficiency.
Strict time excludes equality at $T=1/D_N$.

\subsection*{The inradius for the four fields}
If $NT\to\lambda\in[0,\infty]$, then
\[
 R_N(T)/T^5\ \longrightarrow\ [1-\lambda^{-2}]_+
\]
with the endpoint conventions of Theorem~\ref{thm:sharp}. Indeed
\eqref{eq:four} bounds the depth of any negative-axis endpoint by
$T^5[1-(NT)^{-2}]_+$, since $\tau<T$. For $\lambda>1$ fix
$1<\lambda'<\lambda$ and choose odd $n$ with $nT\to\lambda'$.
At $\tau=(1-\eps)T$ with $(1-\eps)\lambda'>1$ the odd word produces
depth $B\sim T^5(1-\eps)^5(1-((1-\eps)\lambda')^{-2})$.
Starting from $(0,0,-B)$ scale $x,y,t$ by $B^{1/3}$ and $z$ by $B$.
The limiting fields are $(\pm1,\pm1,12X^2)$. Use the four horizontal
velocities $(1,1),(-1,1),(-1,-1),(1,-1)$ for equal scaled times $a$.
The limiting endpoint is $(0,0,-1+16a^3)$, and the first two
velocities are independent. As in Lemma~\ref{lem:close}, dilation
and the two duration variations give radius $(1-\eps)B$ in additional
time $O_\eps(B^{1/3})=o(T)$ with at most four more switches.
Let $\eps\downarrow0$ and then $\lambda'\uparrow\lambda$.

\section{The affine pair by matrix multiplication}\label{sec:affine}
Here we verify \eqref{eq:w}--\eqref{eq:data} for \eqref{eq:aff}.
Use column vectors with leading coordinate $1$. Let $M_\pm$ be the
constant matrices for which
\[
 M_\pm(1,x,y,z)^{\mathsf T}=(0,F_\pm(x,y,z))^{\mathsf T}.
\]
Put
\[
 f(\eta)=-\tfrac14\eta^2-\tfrac98\eta^3+\tfrac{474617}{2016}\eta^4,
 \qquad Q=(1,0,\eta,w+f(\eta))^{\mathsf T},\qquad
 (1,x,y,z)^{\mathsf T}=\exp(-rM_-)\,Q .
\]
This chart has identity derivative at zero. The signed flow here only
defines coordinates. Use $(x,\eta,w)$ in place of $(r,\eta,w)$ by
implicit inversion of the first spatial component. This change also has
identity derivative and fixes the vertical axis. The field $F_-$ keeps
$\eta,w$ constant. With $\dd\hat t=(1-87z)\dd t$ the $x$ components
become exactly $-1,1$ in the two modes.

It remains to compute the other two components of $F_+$ at $w=0$.
In this appendix write $Q_0=Q|_{w=0}$ and
\[
 (0,U,V,W)^{\mathsf T}=\exp(rM_-)\,M_+\,\exp(-rM_-)\,Q_0 .
\]
In physical time the components in $(r,\eta,w)$ on this surface are
\begin{align*}
 D&=U/(1-87f),\\
 G&=V+(13\eta+97f)D/2,\\
 H_0&=W+(-\eta+53f)D/2-f'G .
\end{align*}
Indeed, differentiating the chart and multiplying by $\exp(rM_-)$
gives the three columns $-M_- Q_0,\partial_\eta Q,\partial_w Q$.
After substituting $r=r(x,\eta,0)$ and dividing $G,H_0$ by $1-87z$ we
obtain $g,H$ in \eqref{eq:w}. Off the surface the remaining analytic
terms are divisible by $w$.

\paragraph{Finite calculation.}
Give $r,\eta$ weights $1,2$. Write $O_{\rm wt}(k)$ for a series whose
monomials have weight at least $k$. For $w=0$ one obtains
\begin{align*}
 x&=r+O_{\rm wt}(3),\qquad z=O_{\rm wt}(2),\\
 G&=2r+15r^2+4\eta+O_{\rm wt}(3),\\
 H_0&=\tfrac32(\eta-\tfrac32r^2)^2+O_{\rm wt}(5).
\end{align*}
For a scalar $l$ set $\theta_l(r)=\tfrac32r^2+19r^3+l r^4$. The
higher order calculation needed here is just
\begin{equation}\label{eq:affjet}
 H_0(r,\theta_l(r))=
 \left[\tfrac32\left(l+\tfrac{2549}{16}\right)^2
              -\tfrac{369589791}{1120}\right]r^8+O(r^9).
\end{equation}
For reproducibility, start with $B_0=M_+$ and use
\[
 B_{i+1}=\frac{M_-B_i-B_iM_-}{i+1},\qquad
 (0,U,V,W)^{\mathsf T}=\sum_{i=0}^8 r^i B_i Q_0+O(r^9).
\]
In $D$ multiply $U$ by $1+87f+87^2 f^2$ through weight eight.
For the substitution $\eta=\tfrac32r^2+h r^3+l r^4$, the coefficients
of $H_0$ through order five vanish. Those of orders six and seven are
\[
 \tfrac32(h-19)^2,\qquad
 \tfrac3{16}(h-19)(52h+16l+1561).
\]
At $h=19$ the eighth coefficient is
$3(8960l^2+2854880l-1743736517)/17920$, as in \eqref{eq:affjet}.
The script \texttt{verify\_affine.py} in Online Resource~1 checks
both this chart and the independent graph calculation below.

Take $\theta=\theta_{-2549/16}$. Differentiating \eqref{eq:affjet}
in $l$ and dividing by $r^4$ gives
$(H_0)_\eta(r,\theta(r))=O(r^5)$. This differentiation is valid
coefficientwise because the series is analytic in both arguments.
The chain rule then gives $(H_0)_r(r,\theta(r))=O(r^6)$.
The curve $(r,\theta(r),0)$ is described in the new coordinates by
$\eta=\psi(x)$, $w=0$, with
\[
 \psi(x)=\tfrac32x^2+19x^3+O(x^4),\qquad
 g(x,\psi(x))=2x+21x^2+O(x^3).
\]
In particular $v=2/3-17x/3+O(x^2)$. At fixed $x$, the derivative
$H_\eta$ on the curve is still $O(x^5)$ by the two partial derivative
bounds and the analytic clock factor. Since $x=r+O(r^3)$ there, the
eighth coefficient is unchanged. Finally $H_{\eta\eta}(0,0)=3$ by the
leading term of $H_0$ at $x=r=0$. These are exactly the affine data
in \eqref{eq:data}.

\paragraph{Independent graph check.}
An alternative finite calculation avoids exponentiating either matrix.
Put $Y=y+x^2/2$ in the original coordinates and write $G_\pm,Z_\pm$
for the derivatives of $Y,z$ under the original fields. Solve for the
minus-invariant graph $z=P(x,Y)$ through $P(0,Y)=f(Y)$. Its equation is
\[
 P_x=P_Y G_-(x,Y,P)-Z_-(x,Y,P)+87P P_x .
\]
The right side at weight $j$ uses only $P$ through weight $j$, since
$G_-$ starts in weight two and $P$ starts with $x^2/2$. Integration
in $x$ therefore determines each successive part. Compute $P$ through
weight nine, since $P_x$ lowers weight by one. At
$Y=3x^2/2+9x^3/4-683x^4/4$ this gives
\[
 Z_+-(1-87P)P_x-P_YG_+=-\tfrac{369589791}{1120}x^8+O(x^9)
\]
on the graph. The graph agrees through weight eight with the image of
$w=0$ under the chart above. This check is optional for the proof.

\clearpage

\section{A uniform bound in dimensions one and two}\label{sec:low}

We prove the implication needed for the dimension threshold directly.
A moving comparison graph, suggested during pre-submission review,
handles fields that vanish at the origin.

\begin{prop}\label{prop:plane}
Let $\mathcal F$ be a finite family of real analytic fields near zero
in $\R^n$, $n=1$ or $2$. If $\mathcal F$ is STLC, then for every $T>0$
a neighborhood of zero is reachable in time strictly less than $T$
by nonempty words of at most $\max\{5,|\mathcal F|\}$ positive-time
pieces.
\end{prop}

\begin{proof}
Write $\Phi_F^t$ for the local flow of $F$. It suffices to treat small
$T$, so all the trajectories under consideration stay in one fixed
coordinate neighborhood. We first record how to dispense with an empty
word. Suppose a neighborhood $U$ is covered in time less than $T/2$
using at most $k$ pieces, temporarily allowing the empty word for zero.
Fix a field $F$ nonzero at zero and take $0<s<T/2$ so small that
$\Phi_F^{-s}(0)\in U$. Appending $\Phi_F^s$ covers the neighborhood
$\Phi_F^s(U)$ of zero with at most $k+1$ pieces, all of positive
duration. In particular the return to zero is genuine. Only the choice
of a target in $U$ uses the inverse flow. Such an $F$ exists by
uniqueness and STLC.

In one dimension there must be velocities of both signs at zero.
Otherwise a closed half-line is forward invariant by scalar comparison.
One piece covers each punctured side and the preceding argument applies.

\paragraph{The velocity cone in the plane.}
Let $V$ be the positive hull of the $F(0)$. If $V=\R^2$, there are
$a_F>0$ with $\sum_F a_F F(0)=0$. Indeed express each $-F(0)$ in $V$
and add the relations. In a fixed order use every field once for time
$r a_F$. The endpoint divided by $r$ extends analytically to $r=0$
with value $\sum_F a_F F(0)$. Two columns of its derivative in the
coefficients are independent there. Varying those two coefficients,
the implicit function theorem gives a regular return with positive
coefficients for each sufficiently small $r>0$. Choose $r$ with time
to spare. Nearby coefficients cover a neighborhood and still give
total time below $T$.

If $V$ contains no line, a linear form is strictly positive on the
nonzero generators, by strict separation of their convex hull from zero.
Let $s$ be the total duration on fields nonzero at zero. Gronwall's
inequality bounds the displacement throughout by $Cs$, since the other
fields vanish at zero. The linear form at the endpoint is therefore at
least $cs-CTs\ge0$ for small $T$, contradicting STLC.

It remains that $V$ is a line or a closed half-plane. Take the line
$V\cap(-V)$ as horizontal. Some initial velocities on it point in each
direction, since only generators on this line can contribute to a sum
on the line. Call fields with such nonzero velocities horizontal.
We shall produce points on the negative vertical half-axis by at most
three pieces, continuously in a parameter $r>0$ tending to zero, with
total duration tending to zero. Reflecting the vertical coordinate
then gives the other half-axis.

\paragraph{Short excursions.}
If some initial velocity has negative vertical component, follow its
field for time $r$, then correct the horizontal coordinate by a horizontal
field pointing towards the vertical axis. This takes $O(r)$ time and
changes the height by $O(r^2)$. The first horizontal displacement
has a fixed sign for small $r$ by analyticity, or vanishes identically,
in which case omit the correction. Transversality makes the hitting
time continuous.

Suppose now all initial vertical velocities are nonnegative.
On each side of the vertical axis take $u=x$ or $u=-x$ so that $u\ge0$,
and write $v$ for height. For a horizontal field $F=(P,Q)$ its orbit
through zero is an analytic graph $f$ satisfying $f'=Q(u,f)/P(u,f)$.
Take the lowest graph $a$ among the outgoing fields $P(0)>0$, and the
highest graph $d$ among the incoming fields $P(0)<0$. On a sufficiently
short interval $u>0$ each is realized by a single fixed field, by
finiteness and analyticity. The incoming graph is extended backwards
only to define it. Starting below $d$ near zero and using its field
for positive time reaches the axis strictly below zero, by uniqueness
for the scalar graph equation. The time is $O(u)$ since $P$ is
bounded away from zero.

Thus if $a(r)<d(r)$ on either side, go out to $(r,a(r))$ and return
by the incoming field. Otherwise $\Delta=a-d\ge0$ on both sides.
For any field $F=(P,Q)$ put
\[
 S_F(g)(u)=Q(u,g(u))-P(u,g(u))g'(u).
\]
For a field $Z$ vanishing at zero suppose
$S_Z(a)(u)\sim-bu^k$ with $b>0$. If $\Delta(u)\sim A u^n$ with
$A>0$ and $k<n$, insert a $Z$-piece at $(r,a(r))$ of duration
$\sigma=C r^{n-k}$ with $Cb>A$. If $\Delta\equiv0$, take $\sigma=r$.
During this piece $u=r(1+O(\sigma))$ by Gronwall and $Z(0)=0$.
The relative height $h=v-a(u)$ starts at zero and satisfies
$\dot h=S_Z(a)(u)+O(|h|)$. Hence
$h(\sigma)=-b\sigma r^k(1+o(1))$ by variation of constants.
The new point lies strictly below $d$ at its own horizontal coordinate,
so the incoming field finishes the excursion. All pieces here have
positive duration and the final hitting time varies continuously with $r$.

\paragraph{Why an excursion must exist.}
If all these tests fail on both sides, analyticity gives
$S_Z(a)\ge-C\Delta$ for every $Z$ vanishing at zero. Indeed a negative
leading term must have order at least that of $\Delta$, and when
$\Delta\equiv0$ no negative term can lead. We claim that, uniformly
for $0\le\theta\le1$, the graph $g_\theta=a-\theta\Delta$ satisfies
\[
 S_F(g_\theta)\ge-C_1\Delta\qquad(F\in\mathcal F)
\]
on both sides. For a horizontal field with orbit $f$ and $b_0=a,d$,
\[
 S_F(b_0)=P(u,b_0)\bigl((f-b_0)'+O(|f-b_0|)\bigr).
\]
For outgoing fields $f\ge b_0$ and for incoming fields $f\le b_0$.
The derivative of a nonzero analytic difference vanishing at zero has
the sign of its leading term on $u>0$ and dominates the error. Thus
$S_F(a),S_F(d)\ge0$, including coincident graphs. Interpolating their
slopes gives
$S_F(g_\theta)=(1-\theta)S_F(a)+\theta S_F(d)+O(\Delta)$
by bounded slopes and local Lipschitz continuity in height. For
$Z(0)=0$, the difference from $S_Z(a)$ is
$O(\Delta+u|\Delta'|)=O(\Delta)$, since $P_Z(u,g_\theta)=O(u)$
and $\Delta$ is analytic. Fields with positive initial vertical
component have $S_F(g_\theta)>0$ near zero. This proves the claim.

Choose $H>C_1$ and use $g_{Ht}$ on each side for $0\le Ht\le1$.
These graphs join to a $C^1$ function $G(t,x)$ across $x=0$ because
their values and slopes there vanish. On the graph the time derivative
of $v-G(t,x)$ along any field is $S_F(g_{Ht})+H\Delta\ge0$.
Off the graph it is at least $-C|v-G(t,x)|$ by local Lipschitz
continuity. Gronwall applied to the negative part gives $v\ge G(t,x)$
along every sufficiently short word from zero. This excludes negative
vertical endpoints since $G(t,0)=0$, contradicting STLC.

\paragraph{Filling a neighborhood.}
In each vertical direction the continuous family just obtained extends
to height zero at $r=0$. The intermediate value theorem supplies a
vertical interval about zero in time less than $T/4$, allowing the
empty word only at its center. For each of two oppositely directed
horizontal fields the map $(v,t)\mapsto\Phi_F^t(0,v)$ is a local
diffeomorphism at $(0,0)$. In a smaller neighborhood the sign of the
horizontal displacement agrees with that of $tP(0)$ in the original
horizontal coordinate. Thus the two maps with $0\le t<T/4$ cover a
neighborhood, omitting the last piece when $t=0$. We used at most
four pieces before the final positive-time flow at the start of this
proof. This proves the stated bound.
\end{proof}

\clearpage

\section*{Supplementary information}
\noindent\textbf{Online Resource 1.} Code, exact inputs and verification
records for the algebra, sample trajectories and four-field proof
(\texttt{ESM\_1.zip}). The proofs in the paper are self-contained
with respect to these checks.

\paragraph{Scope of the formal proof.}
The Lean~4 files in \texttt{formal/} and the proof export in
\texttt{verification/} concern only the four fields of
Appendix~\ref{sec:four}. They verify the equivalence between the
differential equations and the explicit flows on each piece, including
uniqueness. Reachability uses nonempty words with positive durations
and total time strictly below $T$. The checked conclusions include
STLC, failure of a uniform bound, $N_*(T)=1/T+O(1)$ and the exact
criterion for odd $N\ge3$. For sufficiency the formal proof solves
for the horizontal coordinates using the first two durations and
applies the intermediate value theorem to the height. The export
does not cover even thresholds, centered inradii, the planar argument
or any two-field result.

\paragraph{Algebra and finite samples.}
The script \texttt{verify.py} checks the quadratic pair and the four modes,
\texttt{verify\_affine.py} the affine jets and constants, and
\texttt{verify\_family.py} the polynomial family.
Using rational arithmetic, \texttt{check\_rationals.py} expands both matrix
exponentials in Appendix~\ref{sec:affine} and checks the constants in
Table~\ref{tab:constants} and \eqref{eq:law}.

For \eqref{eq:pair}, \texttt{simulate.py} uses floating-point arithmetic.
For \eqref{eq:aff}, \texttt{simulate\_affine.py} combines numerical search
with interval verification in Arb. Both scripts keep the mesh smoothing
parameter fixed at $0.0005$. The normalized depth before closing need
not approach \texttt{optimal\_ref}, the signed reference value for the
optimal density.

The script \texttt{check\_cubes.py} verifies six affine returns without a search.
The exact dyadic input for each includes the initial word, a cube
$I$ of center $t_0$ and radius $r$ for three appended durations
$(+,-,+)$, and a matrix $M$. For the endpoint map $F(t)$ after
appending these pieces the test is
\[
 \max_i\left(
 \frac{|(M F(t_0))_i|}{r}+
 \sum_j\sup_{t\in I}|(\operatorname{Id}-M DF(t))_{ij}|
 \right)<1 .
\]
It makes $t\mapsto t-MF(t)$ a contraction into the interior of $I$
with $M DF(t)$ invertible. Its fixed point gives a regular return
since $M$ is invertible. The script checks positivity and a strict
time bound over the cube in the original clock. These examples give
no estimates uniform over words or as $T\downarrow0$.

\section*{Statements and Declarations}

\noindent\textbf{Funding.} This research received no funding.

\noindent\textbf{Competing interests.} The author declares no competing interests.

\noindent\textbf{Author contributions.} As sole author, Haibo Lu is responsible
for the mathematical analysis and the writing of the manuscript.

\noindent\textbf{Data and code availability.} The analytical results
require no external dataset. Online Resource~1 contains the inputs,
code, software versions, instructions and output records for the
computational checks, including the four-field proof export.

\noindent\textbf{Use of artificial intelligence.}
OpenAI GPT-6.3 Astra was used to assist with developing the mathematical
arguments, checking symbolic computations, and drafting and editing the
manuscript. During revision, OpenAI Codex assisted with literature
checks, the planar argument, manuscript editing and the preparation
and testing of Online Resource~1. The author takes responsibility for the mathematical
claims and the final content.

\end{document}